\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,margin=0.88in]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Exact Pair Covering Numbers for Infinite Families via a Singleton Bound}
\author{Thomas James Ball}
\date{Expanded private review draft, 8 December 2026}
\begin{document}
\maketitle
\noindent\href{https://orcid.org/0009-0003-0017-5214}{ORCID 0009-0003-0017-5214}

\subsection*{Abstract}
Let \(C(v,k,2)\) be the minimum number of \(k\)-subsets of a \(v\)-set that cover every pair. For integers \(q\ge3\), \(k\ge q^2+2\) and \(v\ge q(k-1)+1\), forced singleton intersections give \(C(v,k,2)\ge q(q+1)\). At \(v=q(k-1)+1\), Füredi's affine-pencil construction attains the bound whenever an affine plane of order \(q\) exists. We also determine the degree distribution one block size below this range. If \(r\ge3\), every covering of \(r^3+1\) points by \(r^2+r-1\) blocks of size \(r^2+1\) has precisely two points of degree \(r\). All other points have degree \(r+1\). The numerical lower bound at these parameters follows from Hall, Horsley and Stinson. A construction from an affine plane of order \(r\) attains it. Lean checks the singleton bound, the affine-pencil theorem from explicit incidence data, and the two minimum-degree counts. The construction at \(k=r^2+1\) is proved by hand.

\section*{1. Statement}
A pair covering is an indexed list of blocks, each a \(k\)-element set, such that each pair of distinct points occurs in some block. We permit repetitions in the list. They cannot reduce the minimum. Assume \(2\le k\le v\). The degree of a point counts the indices of the blocks containing it.

\textbf{Theorem 1 (singleton bound and exactness).} If \(q\ge3,\ k\ge q^2+2\) and \(v\ge q(k-1)+1\), then \(C(v,k,2)\ge q(q+1)\). If an affine plane of order \(q\) exists, then
\[
 C(q(k-1)+1,k,2)=q(q+1)\qquad\text{for every integer }k\ge q^2+2 .
\]
This includes every prime power \(q\ge3\), with no congruence restriction on \(k\). The lower bound requires only pair coverage. Restrict a covering to \(v_0=q(k-1)+1\) points and pad its shortened blocks with points to size \(k\). This preserves the number of indexed blocks and pair coverage, so it suffices to prove the bound at \(v_0\).

\textbf{Theorem 2 (the adjacent block size).} Let \(r\ge3\) be an integer, and put
\[
 v=r^3+1,\qquad k=r^2+1,\qquad b=r^2+r-1.
\]
Every indexed pair covering with these parameters has exactly two points of degree \(r\). Its other \(r^3-1\) points have degree \(r+1\). If an affine plane of order \(r\) exists, then \(C(v,k,2)=b\).

Sections 2--4 develop the theorem and comparisons of the released v1 preprint \hyperlink{ref11}{[11]}. Section 4.1 identifies the known numerical bound at the adjacent size, and Sections 5--6 prove Theorem 2. At every order admitting an affine plane, lowering the block size from \(r^2+2\) to \(r^2+1\) lowers the exact number on \(v=r(k-1)+1\) from \(r(r+1)\) to \(r(r+1)-1\). The degree assertion in Theorem 2 applies to any cover with the indicated parameters, independently of how it was obtained.

\clearpage
\section*{2. Counting forced singletons}
Suppose there is a cover at \(v_0\) with at most \(m=q(q+1)-1\) blocks. Repeat blocks to reach \(m\). Every point belongs to at least \(q\) blocks, since it has exactly \(q(k-1)\) partners. Call a point \emph{low} if it belongs to exactly \(q\) blocks. Such a point meets each partner exactly once among those blocks. Write \(L\) for the number of low points and \(E\) for the sum of degree minus \(q+1\) over the other points. Counting incidences gives
\[
 mk=(q+1)v_0-L+E,\qquad E=L-(k-q^2+1). \qquad (1)
\]
Since \(E\ge0\), there is a low point \(x\). Its \(q\) blocks, with \(x\) removed, partition the other points into \(q\) classes of size \(k-1\). The \(R=m-q=q^2-1\) remaining blocks omit \(x\). For a class \(A\), let \(\ell\) be its low count and \(e\) its excess. Let \(n_i\) count its points in remaining block \(i\). Write \([\,\cdot\,]\) for an indicator. Then
\[
\begin{aligned}
 \sum_i n_i &= q(k-1)-\ell+e,\\
 \sum_i n_i(k-n_i)&\ge(q-1)(k-1)^2,\\
 \sum_i[n_i=1]&\ge(q-1)\ell . \qquad (2)
\end{aligned}
\]
The first relation counts incidences after subtracting each member's unique block through \(x\). The second counts occurrences of pairs between \(A\) and the other classes. None can appear in a block through \(x\). For the third, a low point of \(A\) has already met every other member of \(A\) in its block through \(x\). It must be alone in \(A\) in each of its \(q-1\) remaining blocks. Distinct low points cannot require the same singleton. Across classes, the sums of \(\ell,e,\sum_i n_i\) are \(L-1,E,Rk\), respectively.

\subsection*{2.1. Block sizes just above \(q^2\)}
For an integer \(a\ge1\) and \(f=k-2a-1\), every integer \(n\) satisfies
\[
 n(k-n)+a(a-1)[n=1]\le fn+a(a+1). \qquad (3)
\]
For \(n\ne1\) the difference is \((n-a)(n-a-1)\ge0\). At \(n=1\) the indicator subtracts that difference. Summing over the remaining blocks and applying (2) gives \(D\ell\le H+fe\), where
\[
 D=f+(q-1)a(a-1),\qquad H=fq(k-1)+a(a+1)R-(q-1)(k-1)^2 .
\]
For \(k=q^2+s,\ 2\le s\le q-1\), take \(a=q+1\). Then \(0\le f\le D,\ D>0\), and expansion gives \(D-H=(s-1)(2q+2-s)>0\). Hence \(D(\ell-e)<D\), and integrality gives \(\ell\le e\) in every class. Summing gives \(L-1\le E\), contrary to (1).

\clearpage
\subsection*{2.2. Larger block sizes}
For all integers \(n\),
\[
 q^2n(k-n)+(k-q)^2[n=1]\le q(q-2)kn+k^2. \qquad (4)
\]
The difference without the indicator is \((qn-k)^2\). At \(n=1\) the indicator makes the difference zero. Sum (4) over blocks and classes, apply (2), and divide by \(q-1\) to obtain
\[
 q^3(k-1)^2+(k-q)^2(L-1)\le q(q^2-1)k^2 .
\]
Equation (1) gives \(L-1\ge k-q^2\). It follows that
\[
 q(k^2-2q^2k+q^2)+(k-q^2)(k-q)^2\le0. \qquad (5)
\]
At \(k=q(q+1)+t,\ t\ge0\), the left-hand side of (5) is
\(2q^3+(q^4+2q^3+2q^2)t+(2q^2+2q)t^2+t^3>0\).
Together the two ranges cover every \(k\ge q^2+2\), proving the lower bound.

\section*{3. Füredi's affine pencil}
We use the construction of Füredi \hyperlink{ref7}{[7, (1.1) and proof of Theorem 3.4]}, written as point multiplicities. Bierbrauer, Marcugini and Pambianco \hyperlink{ref9}{[9, Section 2]} use related integer adjustments on a projective plane. An affine plane of order \(q\) has \(q^2\) points and \(q(q+1)\) lines of size \(q\). Two distinct points determine a unique line, and each point lies on \(q+1\) lines. For prime-power \(q\) the plane over the field with \(q\) elements has lines \(y=ax+b\) and \(x=b\).

Write \(k=qh+r\) with \(1\le r\le q\), taking \(r=q\) when \(q\) divides \(k\). The assumption \(k\ge q^2+2\) gives \(h\ge q\). Choose a point \(c\) and \(r\) lines through it. Replace each noncentral point on these lines by \(h+1\) distinct copies and every other noncentral point by \(h\) copies. Give \(c\) exactly \(h+r+1-q>0\) copies. For \(r<q\), set \(i=q-r\). Füredi's \(i\)-cover assigns weight \(i\) at the centre and weight 1 off the centre on the \(i+1\) complementary lines. Subtraction from \(h+1\) gives these multiplicities. At \(r=q\), uniform replication and restriction also suffice.

The chosen lines are disjoint away from \(c\), so the population is
\[
 hq^2+r(q-1)+(r+1-q)=q(k-1)+1. \qquad (6)
\]
Use one block for each line, containing all copies on it. A line off \(c\) meets each chosen line in at most one point, so its block has size at most \(qh+r\). A line through \(c\) has size at most \((q-1)(h+1)+(h+r+1-q)=k\). Copies of distinct points share the block of their joining line. Copies of one point share the block of any incident line. Pad each short block with points outside it to reach \(k\). This proves the equality in Theorem 1.

\clearpage
\section*{4. Comparison with published bounds}
Counting low points and using a point of minimum degree as an anchor both have precedents. The upper bound of Section 3 is Füredi's \hyperlink{ref7}{[7, (3.4)]}. The following comparisons concern specific lower bounds and their thresholds.

\textbf{Order three.} This case of Theorem 1 follows from Mills's classification \hyperlink{ref8}{[8]}. In the notation of \hyperlink{ref5}{[5, Lemma 3.4 and the following table]}, \(L(11)=5/14\), so an 11-block cover requires \(v/k\le14/5\). At \(v=3k-2\) that ratio exceeds \(14/5\) for every \(k\ge11\), giving the lower bound of 12.

\textbf{Todorov and related bounds.} At \(v_0\), the proof of Theorem 1 of \hyperlink{ref1}{[1]} bounds the number of degree-\(q\) points by \(\max\{k,(q-1)^2\}\). For a hypothetical \(m\)-block cover, this comes from restricting the anchor classes when the census exceeds \(k\). In the range \(k\ge q^2+2\) it yields
\[
 m\ge\left\lceil ((q+1)v_0-k)/k\right\rceil=q(q+1)-1 .
\]
Theorem 3.1(A) of \hyperlink{ref2}{[2]} gives \(\lceil q(q+1)-2q(q-1)/k\rceil\), forcing \(q(q+1)\) when \(k>2q(q-1)\). Corollary 3.2 of \hyperlink{ref2}{[2]} supplies overlapping divisible cases. Classical uniform replication and exact intervals with divisible block sizes also appear in \hyperlink{ref3}{[3, Section 7]} and \hyperlink{ref4}{[4, Theorem 10]}. For unrestricted blocks, Horsley's Theorem 1 \hyperlink{ref3}{[3]} gives \(\lceil v_0(q+1)/(k+1)\rceil\), reaching \(q(q+1)\) for \(k\ge2q^2+q-1\).

\textbf{Hall, Horsley and Stinson.} Assign each point weight \(1/v_0\). An ordinary cover with \(m=q(q+1)-1\) blocks would have maximum block weight \(z=k/v_0\). The data-limit inequality \hyperlink{ref5}{[5, equation (14)]} gives the larger root of the following quadratic as a lower bound for this maximum.
\[
 P_m(z)=m(q^2+q-1)z^2-(q^2+2mq-q-1)z+m-1=0 . \qquad (7)
\]
Here \(P_m(1/q)<0\) and \(k/v_0>1/q\). Multiplying \(P_m(k/v_0)\) by \(v_0^2\) gives
\(-(q-1)[k^2-mk-(m-1)(q-1)]\).
The bracket is negative at \(K-1\) and positive at \(K=q^2+2q-2\), and its other root is negative. This uniform-weight consequence first excludes \(m\) blocks at \(K\). Theorem 1 reaches the same lower bound \(2q-4\) block sizes earlier.

For example, at order 13 Theorem 1 gives 182 blocks for all \(k\ge171\), starting at \(v_0=2211\). For each \(k=171,\ldots,192\) the two Todorov bounds above give 181. The direct uniform-weight cutoff in \hyperlink{ref5}{[5]} is 193. At this endpoint \hyperlink{ref3}{[3, Theorem 14(a)]} and \hyperlink{ref4}{[4, Theorem 18(a)]} both give \(\lceil (13k-12)(14k-91)/(k(k-6))\rceil\), also 181 throughout the interval. The entries of Todorov's 1986 table \hyperlink{ref6}{[6]} remain unchecked.

\subsection*{4.1. The known lower bound at the adjacent size}
Set \(r\ge3,\ v=r^3+1,\ k=r^2+1,\ b=r^2+r-1\). In Lemma 5.3 of Hall, Horsley and Stinson \hyperlink{ref5}{[5]}, the parameter is \(r\) since \(r^2-r+1<m<r^2+r\) for both \(m=b-1\) and \(m=b\). For \(P_m\) in (7) with \(q=r\), direct substitution of the uniform block weight gives
\[
\begin{aligned}
 v^2P_{b-1}(k/v)&=-r(r-1)(r^3-2r^2+4r+3)<0,\\
 v^2P_b(k/v)&=2r(r-1)(r^2-r-1)>0.
\end{aligned}
\]
The first sign excludes \(b-1\) blocks, and repetition of a block would extend a smaller cover to that size. Thus \(C(v,k,2)\ge b\). At \(m=b\), \(P_b(1/r)<0\) and \(k/v>1/r\), so the second sign places \(k/v\) strictly above the larger root. A uniform cover at \(b\) has slack in this inequality. The equality analysis of \hyperlink{ref5}{[5, Lemma 5.4]} therefore does not give its degree counts. The quadratic is equation (14) in the journal and equation (13) in \href{https://arxiv.org/abs/2309.00213}{arXiv:2309.00213v1}.

\clearpage
\section*{5. Two points of minimum degree at \(k=r^2+1\)}
Keep the parameters of Section 4.1. We prove the structural assertion of Theorem 2 for any covering attaining the block count \(b\).

\textbf{Proof of the degree assertion.} Suppose an indexed covering with exactly \(b\) blocks is given. The blocks through \(p\) must cover its \(v-1\) partners, so \(d(p)(k-1)\ge v-1=r(k-1)\). Call a point of degree \(r\) a \emph{centre}. Each centre meets every other point in exactly one indexed block, since all \(r(k-1)\) available incidences with its partners are needed. Todorov \hyperlink{ref1}{[1, Theorem 1]} uses this exactly-once meeting property when his local remainder \(j\) is zero. His upper bound on the number of centres specializes here to \(k=r^2+1\). We use the block through two centres to obtain the upper bound of two. The comparison with possible equality cases in Todorov \hyperlink{ref2}{[2]} remains open.

Let \(A\) be the set of centres, \(n=|A|\), and \(\epsilon(p)=\max\{0,d(p)-(r+1)\}\). Summing the degrees and using \(bk=(r+1)v-2\) gives \[
\sum_{p\in V}\epsilon(p)=n-2. \qquad (8)
\] In particular \(n\ge2\). In fact (8) leaves room for an additional centre for each unit of positive excess. We show that pair coverage excludes this possibility.

\subsection*{5.1. Pairs across the common block}

Choose two centres \(a,c\). Let \(H\) be their unique common block, \(S=H\setminus\{a,c\}\), and \(U=V\setminus H\). Write \[
|S|=r^2-1,\quad N=|U|=r^2(r-1),\quad x=|A\cap S|,\quad e=\sum_{p\in H}\epsilon(p).
\] Call a block \emph{residual} if it contains neither \(a\) nor \(c\). The two centres occur on \(2r-1\) block indices between them, so there are \(M=b-(2r-1)=r(r-1)\) residual indices. For each such \(i\), let \(u_i=|B_i\cap U|\) and put \(z=r(r-1)\). In this section each sum over \(i\) runs over the residual indices.

Each \(p\in U\) occurs in exactly two blocks through the chosen centres, one through each. Its residual degree is \(d(p)-2\). The sum of \(d(p)-(r+1)\) over \(V\) is \(-2\), and its sum over \(H\) is \(e-x-2\). Thus its sum over \(U\) is \(x-e\). Since \((r-1)N=Mz\), double counting gives \[
\sum_i(u_i-z)=x-e. \qquad (9)
\]

Every pair in \(S\times U\) must meet in a residual block. Indeed, a second block through \(a\) or \(c\) and a point of \(S\) would repeat a meeting already in \(H\). A residual block covers exactly \(u_i(k-u_i)\) such pairs, counted with multiplicity across blocks. Put \(D=2z-k=r^2-2r-1>0\). Expanding about \(z\), using (9) and \(Mz(k-z)=(r^2-1)N\), gives \[
(r^2-1)N\le \sum_i u_i(k-u_i)
=(r^2-1)N+D(e-x)-\sum_i(u_i-z)^2 .
\] In particular, \[
\sum_i(u_i-z)^2\le D(e-x). \qquad (10)
\]

\clearpage
\noindent Now fix a centre \(h\in S\). Its \(r-1\) blocks other than \(H\) are residual, and together they must meet all \(N\) points of \(U\). Each has at most \(k-1=r^2\) points in \(U\). Since \((r-1)r^2=N\), each has exactly \(r^2\) there and hence only \(h\) in \(H\). Distinct centres in \(S\) therefore give disjoint lists of these residual indices. Each listed index contributes \((r^2-z)^2=r^2\) to (10). We have proved \[
e\ge\beta x,\qquad \beta=1+\frac{r^2(r-1)}{D}>r-1 . \qquad (11)
\]

\subsection*{5.2. Excluding a third centre}

For any indexed block \(B\), put \(a_B=|A\cap B|\) and \(e_B=\sum_{p\in B}\epsilon(p)\). Equation (11) gives \(e_B\ge\beta(a_B-2)\) when \(a_B\ge2\), and the same inequality is automatic for \(a_B<2\). Two counts over all indexed blocks give \[
\sum_B a_B e_B=n(n-2),\qquad
\sum_B a_B(a_B-2)=n(n-r-1).
\] For the first identity, each point of positive excess meets each of the \(n\) centres once, and (8) gives its total weight summed over points. For the second, the sum of \(a_B(a_B-1)\) counts the \(n(n-1)\) ordered pairs of distinct centres once each, while \(\sum_B a_B=nr\). Multiplying the block inequality by \(a_B\), summing, and dividing by \(n\) gives \[
n-2\ge\beta(n-r-1),\qquad n\le r+1+\frac{D}{r^2}<r+2 .
\] Thus \(n\le r+1\). Every block has \(e_B\le n-2\le r-1\) by (8), so (11) rules out three centres in one block.

Suppose \(n\ge3\) and take any block \(H\) through two centres. Then \(x=0\), and a third centre \(t\) lies outside \(H\). If \(e_H=0\), (10) forces every residual block to have \(u_i=z\), hence to contain \(k-z=r+1\) points of \(S\). The centre \(t\) belongs to exactly \(r-2\) residual blocks, as its other two blocks meet \(a\) and \(c\) separately. Only its residual blocks can cover its pairs with \(S\). But \((r-2)(r+1)<r^2-1=|S|\). Therefore every block containing two centres has positive integer excess.

Fix one centre \(a\). Its meetings with the other \(n-1\) centres occupy distinct blocks, because no block contains three centres. These blocks alone contribute at least \(n-1\) to \(\sum_{B\ni a}e_B\). Yet each point of positive excess meets \(a\) once, so that sum equals \(n-2\) by (8). This contradiction proves \(n=2\). Equation (8) now makes every excess zero and gives the asserted degree distribution. \(\square\)

\textbf{Corollary 3.} Let \(H\) be the common block of the two centres. Each residual block has \(r(r-1)\) points outside \(H\) and \(r+1\) points in \(H\). Every pair in \(S\times U\) occurs exactly once. In particular the covering has no repeated block rows.

\textbf{Proof.} Now \(x=e=0\), so (10) forces \(u_i=z\) throughout. The displayed cross-pair count preceding (10) is an equality, and every cross pair is covered. A repeated residual block would repeat a cross pair. Repeating a block through a centre would repeat one of that centre's meetings. \(\square\)

This also recovers the known numerical lower bound. A covering with fewer than \(b\) blocks could be padded to \(b\) by repeating a block, contrary to Corollary 3.

For example, \(C(28,10,2)=11\) is recorded in \hyperlink{ref10}{[10, Theorem 1.31(9)]}. Theorem 2 gives two points of degree 3 and twenty-six of degree 4 in every such 11-block covering.

\clearpage
\section*{6. Attainment at the adjacent block size}
\textbf{Proposition 4.} If an affine plane of order \(r\ge3\) exists, there is a pair covering with the parameters of Theorem 2. Consequently \(C(r^3+1,r^2+1,2)=r^2+r-1\) at each such order, including all prime powers \(r\ge3\).

\textbf{Proof.} Choose two parallel classes as rows and columns, indexed from 1 to \(r\) in each class. Give their lines the weights \[
w_1=\lfloor r/2\rfloor,\qquad w_2=\lceil r/2\rceil,\qquad w_3=\cdots=w_r=r.
\] Replace the affine point in row \(i\) and column \(j\) by a disjoint set of \(m_{ij}=w_i+w_j-(r-1)\) points. All multiplicities are nonnegative since \(2\lfloor r/2\rfloor\ge r-1\). Call the resulting set \(U\). As \(\sum_j w_j=r(r-1)\), row \(i\) contains \(rw_i\) points, and the same holds for column \(i\). Thus \(|U|=r^2(r-1)\). Merge the first two rows into one set and likewise the first two columns. Each resulting row or column set has size \(r^2\), and there are \(r-1\) of each. A line in any other parallel class meets every original row and column once. Its new size is \(2\sum_iw_i-r(r-1)=r(r-1)\).

Adjoin points \(a,c\) and a set \(S\) of \(r^2-1\) further points. Form the following blocks.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Take \(H=\{a,c\}\cup S\).
\item
  Adjoin \(a\) to each of the \(r-1\) row sets and \(c\) to each of the \(r-1\) column sets.
\item
  Partition \(S\) into \(r-1\) groups of size \(r+1\), indexing the groups by the remaining parallel classes. Add each group to all \(r\) lines of its class, using the replaced point sets on those lines.
\end{enumerate}

There are \(1+2(r-1)+r(r-1)=b\) blocks, each of size \(k\), on \(|U|+|H|=v\) points. Two points of \(U\) over distinct affine points meet on the block from their joining line, including when that line has been merged. Two over the same affine point share its row block. Each point of \(U\) meets \(a\) and \(c\) in its row and column blocks, and meets every group of \(S\) on the line through its affine point in the corresponding class. The remaining pairs lie in \(H\). The numerical lower bound in Section 4.1 gives the asserted equality. \(\square\)

The line multiplicities in Füredi \hyperlink{ref7}{[7, Section 3]} provide a precedent for replacing affine points. In Proposition 4 two modified parallel classes supply the blocks through the centres outside their common block. The construction proves the existence assertion in Theorem 2, in particular at every prime-power order \(r\ge3\). Its proof in this section is hand-checked.

\section*{7. Verification and scope}
The companion supplement uses core Lean 4.33.1. In the singleton tree, \texttt{coveringLower} proves the lower bound of Theorem 1 for arbitrary Boolean incidence rows. The declaration \texttt{exactFromPencil} proves existence and the matching lower bound from explicit hypotheses on line sizes, pair coverage, a pencil, and intersections. Standard finite-field geometry supplies those data for prime powers.

In the boundary tree, \texttt{exactly\_two\_degree\_r} and \texttt{exactly\_two\_minimum\_attendance} count the points in Theorem 2 for any indexed cover. Distinct indices may specify equal incidence rows. The remaining degrees follow by (8), the cross-pair corollary by (10), and the boundary construction by Proposition 4. The numerical comparison with \hyperlink{ref5}{[5]} is the substitution in Section 4.1. The verification map accompanying this draft gives the full declaration names and replay commands.

\clearpage
\section*{References}
\begin{enumerate}
\tightlist
\item \hypertarget{ref1}{} D. T. Todorov, \href{https://old.renyi.hu/bolyai_archivum/37-2.PDF\#page=260}{Some coverings derived from finite planes}, in \emph{Finite and Infinite Sets} (Eger, 1981), Colloquia Mathematica Societatis János Bolyai 37, North-Holland, 1984, pp. 697--710.
\item \hypertarget{ref2}{} D. T. Todorov, \href{https://doi.org/10.1007/BF02124682}{Lower bounds for coverings of pairs by large blocks}, \emph{Combinatorica} 9 (1989), 217--225.
\item \hypertarget{ref3}{} D. Horsley, \href{https://arxiv.org/html/1409.0485\#S7}{Generalising Fisher's inequality to coverings and packings}, \emph{Combinatorica} 37 (2017), 673--696.
\item \hypertarget{ref4}{} D. Horsley and R. Singh, \href{https://doi.org/10.1002/jcd.21591}{New lower bounds for \emph{t}-coverings}, \emph{Journal of Combinatorial Designs} 26 (2018), 369--386.
\item \hypertarget{ref5}{} J. L. Hall, D. Horsley and D. R. Stinson, \href{https://doi.org/10.1007/s10623-024-01418-6}{Bounds on data limits for all-to-all comparison from combinatorial designs}, \emph{Designs, Codes and Cryptography} 92 (2024), 2863--2879.
\item \hypertarget{ref6}{} D. T. Todorov, \href{https://www.math.bas.bg/smb/PK/15-1986.pdf\#page=4}{A table for the coverings of pairs}, \emph{Mathematics and Education in Mathematics}, Proceedings of the Fifteenth Spring Conference of the Union of Bulgarian Mathematicians, 1986, pp. 472--481. Citation verified from the contents; the table was not available for inspection.
\item \hypertarget{ref7}{} Z. Füredi, \href{https://doi.org/10.1016/0012-365X(89)90088-5}{Covering the complete graph by partitions}, \emph{Discrete Mathematics} 75 (1989), 217--226. See (1.1), the construction in the proof of Theorem 3.4, and (3.4) in the \href{https://www.renyi.hu/~furedi/PUBS3/furedi_088b_covering_by_partitions.pdf}{author-hosted full text}.
\item \hypertarget{ref8}{} W. H. Mills, \href{https://combinatorialpress.com/ars/vol8/}{Covering designs I: Coverings by a small number of subsets}, \emph{Ars Combinatoria} 8 (1979), 199--315.
\item \hypertarget{ref9}{} J. Bierbrauer, S. Marcugini and F. Pambianco, \href{https://digitalcommons.mtu.edu/michigantech-p/8252/}{Projective planes, coverings and a network problem}, \emph{Designs, Codes and Cryptography} 29 (2003), 71--89, \href{https://doi.org/10.1023/A:1024140122167}{doi:10.1023/A:1024140122167}. See Section 2 for the projective-plane construction.
\item \hypertarget{ref10}{} D. M. Gordon and D. R. Stinson, \href{https://dmgordon.org/papers/hcd.pdf\#page=4}{Coverings}, in C. J. Colbourn and J. H. Dinitz (eds.), \emph{Handbook of Combinatorial Designs}, 2nd ed., Chapman \& Hall/CRC. See Theorem 1.31(9).
\item \hypertarget{ref11}{} T. J. Ball, \href{https://doi.org/10.5281/zenodo.24912097}{Exact Pair Covering Numbers for Infinite Families via a Singleton Bound}, v1, Zenodo, 7 December 2026. doi:10.5281/zenodo.24912097.
\end{enumerate}

\smallskip
\noindent\textbf{Research assistance.} Thomas James Ball directed the project, including the move from individual instances to a general lower bound. ChatGPT (OpenAI) contributed to argument development, formalization and manuscript preparation. For v1, Claude independently rebuilt and audited the Lean source, and Gemini and GrokBot checked comparisons and investigated earlier work. The expanded supplement has a separate clean-build receipt. This draft is for author review. The manuscript has not been peer reviewed.

\smallskip
\noindent\textbf{Data and code.} The two proof trees, pinned toolchain, checksums and local replay instructions accompany this manuscript. No empirical data were used.
\end{document}